\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=26mm,headheight=15pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,microtype,xcolor}
\definecolor{ink}{RGB}{25,62,85}
\usepackage[bookmarksnumbered,colorlinks,allcolors=ink,pdfencoding=auto,psdextra]{hyperref}
\hypersetup{pdftitle={Prescribed Brauer--Manin obstructions in constant field towers},pdfauthor={Dr Raj Kadiwar},pdfsubject={Preprint. Version 1, 3 January 2027.}}
\newtheorem{thm}{Theorem}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}

\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}

\newcommand{\Z}{\mathbf Z}
\newcommand{\Q}{\mathbf Q}
\newcommand{\F}{\mathbf F}
\newcommand{\PP}{\mathbf P}
\newcommand{\A}{\mathbf A}
\newcommand{\Kloc}{\mathcal B}
\newcommand{\Sh}{\mathrm{Sha}}
\DeclareMathOperator{\Br}{Br}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\inv}{inv}
\DeclareMathOperator{\res}{Res}
\DeclareMathOperator{\NS}{NS}
\DeclareMathOperator{\im}{im}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\ppart}{\{p'\}}
\numberwithin{equation}{section}
\newcommand{\CorrespondenceEmail}{raj@kadiwar.com}
\newcommand{\ResearcherORCID}{https://orcid.org/0009-0004-8999-0262}
\hypersetup{pdfinfo={AuthorGivenName={Raj},AuthorFamilyName={Kadiwar},AuthorAffiliation={Independent Researcher, London, United Kingdom},AuthorORCID={\ResearcherORCID},AuthorEmail={\CorrespondenceEmail},Version={1}}}
\definecolor{titleInk}{RGB}{14,52,81}
\definecolor{titleSea}{RGB}{0,90,88}
\begin{document}
\thispagestyle{plain}
\begin{center}
\vspace*{-24.31pt}
{\small\color{titleSea}\textsc{Preprint}\enspace $\cdot$\enspace Version 1\enspace $\cdot$\enspace 3 January 2027}\par
\vspace{6pt}
{\LARGE\bfseries\color{titleInk}Prescribed Brauer--Manin obstructions\\in constant field towers\par}
\vspace{12pt}
{\large\bfseries Dr Raj Kadiwar\par}
\end{center}
\begin{abstract}
Over a fixed global function field we prescribe a nonzero finite abelian group of order prime to the characteristic and a character on it, possibly zero. We construct a smooth projective variety on which this group is exactly the kernel of localization of the Brauer group modulo constants. The character gives the invariant sum. We compute the kernel, the index and the simultaneous obstruction from all classes of order dividing a given integer throughout the tower of constant extensions. The full Brauer quotient is infinite, with exponent equal to that of the prescribed group. Over a positive-genus base a threefold with everywhere good reduction suffices. Over the rational base every nonempty finite set of bad places can be prescribed. We prove complementary lower bounds on the support of bad reduction, including an everywhere-good vanishing theorem without an Albanese hypothesis.
\end{abstract}
\section{The arithmetic prescription}\label{sec:statement}

Let \(k=\F_q(C)\), where \(C\) is a smooth projective geometrically connected curve over \(\F_q\) of characteristic \(p>0\). Put \(k_r=k\F_{q^r}\) and \(X_r=X_{k_r}\). For a smooth projective geometrically integral variety over a global field \(F\), write
\[
 D(Y)=\Br(Y)/\Br_0(Y),\qquad
 \Kloc(Y)=\ker\left(D(Y)\longrightarrow\prod_v D(Y_{F_v})\right).
\]
We use the cohomological Brauer group and the image of \(\Br F\) for \(\Br_0(Y)\). A class in the local kernel becomes a field class at every completion. This is a condition on the class itself. Constancy of its evaluation on local points is weaker.

For \(h,j\ge1\), consider a family of local zero-cycles of degree \(h\) at every place. We test it against the inverse image \(T_j(Y)\subset\Br Y\) of \(D(Y)[j]\), using the sum of the local evaluations. For \(\sum_P n_P[P]\) over \(F_v\) and \(\alpha\in\Br Y\), our convention at \(v\) is
\[
 \sum_P n_P\operatorname{inv}_{\kappa(P)}\bigl(\alpha(P)\bigr).
\]
At a separable point this agrees with taking the invariant after corestriction. For a field class restriction multiplies the invariant by the full local degree, including any inseparable degree. Indeed for unramified characters paired with a uniformizer the two factors are the residue degree on characters and the ramification index on valuations. These classes generate the local Brauer group. Field classes contribute zero by reciprocity. The subgroup \((\Br Y)[j]\) of actual \(j\)-torsion is a priori smaller. Properness and spreading out make the invariant sum finite for each class.

\begin{thm}\label{thm:main}
Fix a nonzero finite abelian group \(B\) of order prime to \(p\) and a homomorphism \(\theta:B\to\Q/\Z\). Write \(e=\exp B\), \(d=|\im\theta|\). Let \(L/k\) be a finite separable extension of degree \(a\) with full constants \(\F_q\), whose smooth projective curve has positive genus. One can take \(L=k\) when \(C\) has positive genus.

There is a smooth projective geometrically integral \(X/k\) of dimension \(3a\), with zero Albanese variety and finite abelian geometric \'{e}tale fundamental group. It has a smooth projective model off the ramified places of \(L/k\), has bad reduction at each ramified place and acquires good reduction after locally splitting the embeddings of \(L\). Simultaneously for all \(r\ge1\) the following conclusions hold.
\begin{enumerate}
\item The whole group \(\Kloc(X_r)\) is algebraic and identified with \(B\). For \(r\mid s\) restriction is the identity and corestriction is multiplication by \(s/r\). There are representatives of the orders prescribed by the cyclic summands already over \(k\).
\item The full group \(D(X_r)\) has exponent \(e\). Its algebraic part contains a direct sum of infinitely many cyclic groups of order \(e\), disjoint from \(\Kloc(X_r)\).
\item There are points everywhere locally. On every family of local zero-cycles of common degree \(h\), the sum of invariants of \(b\in B\) is \(rh\,\theta(b)\). The index and the least degree of a closed point are both \(d/\gcd(d,r)\), attained by an extension of constants.
\item The following conditions are equivalent.
\begin{enumerate}
\item Effective local zero-cycles of degree \(h\) exist simultaneously orthogonal to \(T_j(X_r)\).
\item Local zero-cycles of degree \(h\), possibly signed, exist simultaneously orthogonal to \((\Br X_r)[j]\).
\item \(rh\,\theta(B[j])=0\).
\end{enumerate}
\end{enumerate}
\end{thm}

In degree one the effective cycles in (4) are points. The test includes classes outside the algebraic Brauer group whenever they occur. Passing one truncated test does not suffice to produce a global cycle. If \(d\mid rh\), the point in (3) does give a global effective cycle of degree \(h\). For the zero group, projective space has the elementary arithmetic properties with no bad places. The assertions on infinitude and exact bad places above use \(B\ne0\).

\begin{ex}\label{ex:threshold}
Let \(B=\Z/\ell^{b+t-1}\) for a prime \(\ell\ne p\) and \(b,t\ge1\), and let \(\theta(1)=1/\ell^b\). The index over \(k\) is \(\ell^b\), whereas the least detecting order for adelic points is \(\ell^t\). At constant level \(r\) and local degree \(h\) the least detecting order is \(\ell^{t+v_\ell(rh)}\) when \(v_\ell(rh)<b\). Otherwise there is no obstruction. Indeed for \(j\) of \(\ell\)-adic valuation \(c\), the elements of \(B[j]\) are the multiples of \(\ell^{\max(0,b+t-1-c)}\).
\end{ex}

\begin{thm}\label{thm:places}
If \(C\) has positive genus, the prescription in Theorem~\ref{thm:main} is possible with everywhere good reduction in dimension three. For any \(C\) and any nonempty finite set \(S_0\) of closed points, it is possible with bad reduction exactly at \(S_0\) in dimension \(3p\).

For \(C=\PP^1\), everywhere good reduction forces \(\Kloc(X)\ppart=0\) for \emph{every} smooth projective geometrically integral \(X\), without a point, a joint smooth model or an Albanese assumption. The statement remains true after each constant extension.

Suppose now \(C=\PP^1\) and the geometric Albanese is zero. If the action on \(\NS(X_{\bar k})\otimes\Z_\ell\), \(\ell\ne p\), is tame and ramified at at most two geometric points, then \(\Kloc(X)\{\ell\}\) vanishes after an extension of constants of degree at most two. For support on rational points it vanishes already over \(k\). For support on one quadratic point it is killed by two over \(k\). Conversely every \(S_0\) of total geometric size at least three occurs in Theorem~\ref{thm:main} with tame potential good reduction.
\end{thm}

Here braces denote the indicated primary or prime-to-\(p\) torsion. Good reduction means the existence of a smooth proper model locally. Hence one prescribed closed point suffices, and is necessary over the rational base in the sense that some bad place is required. With persistence in the whole constant tower, zero Albanese and tame action as above for the primes dividing \(e\), the sharp minimum \emph{geometric} size there is three. A quadratic point is two geometric points. The last assertion about vanishing after extension does not imply vanishing at the first level.

\subsection*{Method and antecedents}
P\'al and Schlank identify the everywhere locally trivial subgroup of the Brauer group of an embedding problem by a Tate--Shafarevich group and describe its duality pairing \cite[Proposition 2.7 and Theorem 1.4]{PS}. Rungtanapirom \cite{Rung} realizes extensions by finite groups geometrically. We build on both results. The extra arithmetic requirements call for one finite permutation set valid in all constant extensions, explicit factor sets on specified subgroups, and an everywhere smooth geometric realization admitting local points on a common auxiliary cover. A power argument on the arithmetic fundamental group handles mixed classes, including at two.

Liang and Liu \cite[Theorem 5.1]{LL} prescribe a finite \emph{full} Brauer quotient and a precisely obstructing subgroup over number fields with a roots-of-unity condition. Berg and collaborators \cite{Berg} study how many classes are needed. Here the prescribed finite group is the full \emph{local kernel}. A single element witnesses each failure in Theorem~\ref{thm:main}(4). Our positive assertion concerns simultaneous success against the entire group killed by \(j\) modulo constants. The passage through Weil restriction is specific to our construction. Comparisons of full adelic Brauer sets alone would not give these order tests.

The proof begins over the positive-genus curve of \(L\). We then work directly on the product over the embeddings of \(L\), including when the product has a single factor. This keeps mixed commutators visible. The last two sections deal with the support of the bad places.

\section{A finite construction over the positive-genus curve}\label{sec:curve}

Write \(D\) for the smooth projective curve of \(L\), \(D_r=D\times_{\F_q}\F_{q^r}\), and \(L_r=Lk_r\). The field of constants condition implies \(L\otimes_k k_r=L_r\). Use a common separable closure \(K\) of \(k\) containing the chosen copy of \(L\). Set
\[
 J_r=\Gal(K/k_r),\qquad J_{L,r}=\Gal(K/L_r),\qquad \Pi=\pi_1(D).
\]
All cochains of profinite groups with discrete coefficients are continuous. We identify a lisse finite group and its geometric fibre with action when the base is clear. For a finite Galois module \(M\) over a global field \(F\), \(\Sh^i(F,M)\) denotes the kernel of localization of \(H^i(F,M)\) at all places.

Choose a decomposition into nontrivial cyclic prime-power summands
\[
 B=\bigoplus_i\Z/n_i,\qquad \theta(1_i)=a_i/n_i\pmod{\Z},
       \qquad 0\le a_i<n_i.
\]
Allow repeated orders and zero characters. Set \(N=e\) for odd \(e\) and \(N=2e\) for even \(e\). The extra factor will handle sign pairings.

\begin{lem}\label{lem:slots}
There is a finite \(\Pi\)-set \(S\) and a class \(\Omega\in H^2(D,\mu_N)\) of geometric trace one with the following properties.
\begin{enumerate}
\item Every cyclic subgroup of the chosen finite quotient acting on \(S\) has a fixed point in \(S\).
\item At every level \(r\), each \(\pi_1(D_r)\)-orbit has length divisible by \(N\). The corresponding finite \'{e}tale cover kills \(\Omega|_{D_r}\).
\end{enumerate}
\end{lem}

\begin{proof}
First, finite lisse cohomology of order prime to \(p\) on \(D\) and its connected finite \'{e}tale covers is computed by their fundamental groups. Here is the covering argument. Pass to a cover trivializing the coefficients. Geometrically a degree-one class dies on a torsor. A degree-two class dies on a further connected \'{e}tale cover of degree divisible by the coefficient exponent, by the trace formula. Such covers exist by the prime-to-\(p\) abelian fundamental group of a curve of positive genus. All connected geometric covers still have positive genus by Riemann--Hurwitz. Higher geometric cohomology vanishes. Descend the covers after enlarging constants. The remaining positive constant-field filtration in Hochschild--Serre is in degree one of the finite constants with finite coefficients and dies on enlarging them again. Thus positive cohomology vanishes in the directed limit and Cartan--Leray gives the asserted comparison. The geometric version follows by the same argument.

Second, \(\Pi\) has no element of order \(\ell\) for any prime \(\ell\mid N\). Such an element would lie in the geometric group, since the constant quotient is \(\widehat\Z\). Choose a finite quotient of the geometric group in which it survives. The open preimage of the image cyclic subgroup retracts onto \(\Z/\ell\). Its third cohomology with \(\F_\ell\) coefficients would contain that of the cyclic group, contrary to the geometric comparison.

Hochschild--Serre and cohomological dimension one of the constants give a class of geometric trace one. Represent it on a finite quotient \(G_0\) of \(\Pi\) carrying the coefficient action. We can dominate \(G_0\) by a finite quotient \(G\) on which the class restricts trivially to every cyclic subgroup. For each \(\ell\mid N\) put \(u_\ell=v_\ell(|G_0|)\), \(v_\ell'=v_\ell(N)\). The compact set
\[
 \{x^{\ell^{u_\ell+v_\ell'}}:x\in\Pi\setminus\ker(\Pi\to G_0)\}
\]
omits the identity. Choose an open normal subgroup inside that kernel disjoint from all these finitely many compact sets, and take the quotient \(G\).

For a cyclic \(\ell\)-subgroup of \(G\) of order \(f\) with image of order \(f_0>1\), the construction gives \(\ell^{v_\ell'}\mid f/f_0\). In a group extension representing the \(\ell\)-primary class over \(G_0\), a lift of the image generator has \(f_0\)-th power in the coefficient group. Its \(f\)-th power is therefore one. Pairing this lift with the chosen generator splits the pullback. A trivial image needs no argument. Transfer from the Sylow subgroups now proves the cyclic assertion, also for nontrivial coefficient action.

Take \(S=\coprod_{A\le G,\ A\ {\rm cyclic}}G/A\). Each point stabilizer on restriction to \(\pi_1(D_r)\) maps into a conjugate of a cyclic group, so the associated cover kills the class. Corestriction multiplies it by the orbit length. Its pullback from \(D_r\) to the curve over \(\overline{\F}_q\) still has trace one, even when \(r\) is divisible by \(N\), so \(N\) divides the orbit length.
\end{proof}

For every \(i\) use the sequence of lisse sheaves and its Cartier dual
\begin{equation}\label{eq:sequences}
\begin{aligned}
 0&\longrightarrow\mu_{n_i}\xrightarrow{\Delta}
 P_i=\mu_{n_i}[S]\longrightarrow V_i\longrightarrow0,\\
 M_i&=V_i^\vee=\ker\left((\Z/n_i)[S]\xrightarrow{\ \sum\ }\Z/n_i\right).
\end{aligned}
\end{equation}
The first arrow is the constant vector. The \(V_i\) are free over their coefficient rings. Put \(V=\bigoplus V_i\) and \(M=\bigoplus M_i\). At every place the image is cyclic by unramifiedness and thus fixes a slot, giving a local splitting. By Lemma~\ref{lem:slots} the augmentation of the invariant part is zero at every constant level. Localization is injective in degree one for the permutation module by Shapiro and Chebotarev on each orbit field. The boundary of \(1\) in the dual sequence consequently identifies
\begin{equation}\label{eq:sh}
                 \Z/n_i \simeq \Sh^1(L_r,M_i)
\end{equation}
compatibly with restriction, since \(J_{L,r}\to\pi_1(D_r)\) is surjective.

\subsection{A factor set with prescribed values}
Map \(\Omega\) to \(\omega_i\in H^2(D,\mu_{n_i})\) by the \(N/n_i\)-power map. This class has trace one and dies on the orbit covers. By Shapiro its image in \(H^2(D,P_i)\) is zero. Lift it to \(\xi_i\in H^1(D,V_i)\) via the boundary in \eqref{eq:sequences}. Let \(\chi_i\) be the character of the constants sending arithmetic Frobenius to \(1\bmod n_i\). Put
\[
       \bar c_i=\chi_i\smile\xi_i\in H^2(D,V_i),\qquad
       c_i=\bar c_i|_L .
\]

\begin{lem}\label{lem:cup}
The class \(c_i\) has order \(n_i\) and is locally zero. After simultaneous unit rescaling of \(\xi_i,\omega_i,\bar c_i,c_i\) for each \(i\), there is a normalized \(P_i\)-valued cocycle \(b_i\) on \(J_{L,1}\) projecting to the actual cup cocycle \(u_i\) of \(\bar c_i\). Its local classes are \(\Delta b_{iw}\) for unique \(b_{iw}\in\Br(L_w)[n_i]\) with
\[
                   \sum_w \inv_w b_{iw}=1/n_i\pmod{\Z}.
\]
\end{lem}
\begin{proof}
The image of \(\bar c_i\) in \(H^3(D,\mu_{n_i})\) is \(\pm\chi_i\smile\omega_i\), of order \(n_i\) by Hochschild--Serre and geometric trace. Classes killed by passage to the generic point come from \(H^0(w,V_i(-1))\) by localization and purity. These lift to the corresponding \(P_i\)-groups by the fixed slot, so their Gysin images have zero connecting image. Thus the generic order is still \(n_i\). Local vanishing follows by extending over the henselian local rings and using the cohomological dimension of their finite residue fields.

Take normalized cocycles for the two factors of the cup product and use left cochains, so that
\[
              u_i(\sigma,\tau)=\chi_i(\sigma)\,\sigma\xi_i(\tau).
\]
Since \(H^3(L,\mu_{n_i})=0\), a lift exists in cohomology. Adjust a representative by the differential of a lifted one-cochain to have exactly this projection. The local diagonal classes exist and are unique by the splitting. By Shapiro the lift gives Brauer classes on the orbit fields. They have finite local support, so the diagonal classes do too by local injectivity.

If an integer kills the sum of the invariants, the multiplied tuple comes from a global Brauer class of order dividing \(n_i\), by the global invariant sequence. Its diagonal agrees with the multiplied lift in \(H^2(L,P_i)\) by injectivity of Brauer localization on the orbit fields. The same integer kills \(c_i\). Hence the invariant sum is primitive and unit rescaling makes it \(1/n_i\). The rescaled traces need only be primitive from now on.
\end{proof}

Choose a single finite quotient \(H\) of \(\Pi\) above \(G\) carrying the actions, \(\chi_i,\xi_i\) and their cup representatives. The lifts \(b_i\) need not live on \(H\). With \(u=(a_i u_i)_i\) form \(\Gamma=V\times_u H\). Thus \((v,\sigma)(w,\tau)=(v+\sigma w+u(\sigma,\tau),\sigma\tau)\). Put
\begin{equation}\label{eq:lower}
 \begin{aligned}
 H_r&=\im(\pi_1(D_r)\to H),& g_{ir}&=\gcd(n_i,r a_i),\\
 V(r)&=\bigoplus_i g_{ir}V_i,&
 \Gamma'_r&=V(r)\times_u H_r\ \subset\Gamma .
 \end{aligned}
\end{equation}
This is a subgroup because \(\chi_i(H_r)\subset r(\Z/n_i)\). Also \(u|_{H_d^2}=0\) since \(n_i\mid d a_i\). These are identities on cochains. A vanishing assertion only at the level of the cohomology class would not give the indicated coordinate sections.

\section{One geometric realization for every constant level}\label{sec:geo}

The geometric construction has two tasks. It must provide a global point over one particular constant extension and local points on many different covers over all constant extensions. The next lemma separates these tasks from the cohomological calculation.

\begin{lem}\label{lem:bert}
Let \(\Gamma\) be any finite constant group over \(\F_q\). Given finitely many smooth projective curves, possibly disconnected, with free \(\Gamma\)-action over \(\F_q\), there is a smooth geometrically connected projective complete intersection \(W\) of dimension three over \(\F_q\) containing the curves equivariantly. Its free action is induced by a linear representation. It can be chosen so that
\begin{equation}\label{eq:frob}
 \text{for every }i\ge1,\ \gamma\in\Gamma,\quad
 \exists w\in W(\overline{\F}_q)\quad \mathrm{Fr}_q^i(w)=\gamma w,
\end{equation}
where Frobenius is arithmetic.
\end{lem}

\begin{proof}
First obtain a smooth geometrically connected curve \(C_0\) with free action. Use \cite[Proposition 2.1]{Rung} for a surface over \(\mathbf F_q\) with trivial extension of the base field. Take the inverse image of a smooth hypersurface section of high degree on its smooth projective quotient, by finite-field Bertini \cite{Poonen}. The inverse image is smooth by \'etaleness and geometrically connected by ampleness and Serre vanishing, using duality for \(H^1\) of the negative line. Include \(C_0\) among the prescribed curves. For all sufficiently large \(i\) the Weil bound on the twists of \(C_0\) gives \eqref{eq:frob} already, uniformly in \(\gamma\), since the genus is unchanged. For the finitely many missing pairs add a disjoint finite \'etale scheme for each. Over \(\mathbf F_{q^i}\) take a free left \(\Gamma\)-set with Frobenius acting by right multiplication by \(\gamma\). It has a geometric point with the required relation. View it as a scheme over \(\mathbf F_q\) by composition of structure maps.

Embed the disjoint union \(T_0\) of all prescribed schemes equivariantly into projective space by a linear representation. Tensor the translates of an ample line bundle to obtain a linearized one and use a high power. Add enough copies of the regular representation to make the ambient dimension at least four and the complement of the free locus of codimension greater than three. Indeed for each nonidentity element its projectively fixed locus is a union of eigenspaces and their codimensions grow linearly with the number of copies, also in modular characteristic. The prescribed subscheme lies in the free locus by equivariance. Form the finite projective quotient \(Q\) of this ambient space as in the cited proof. Its free part is smooth, and the image of \(T_0\) there is smooth of dimension at most one on each component, by descent along the \'etale torsor. The image of the nonfree locus has the same codimension as upstairs.

Embed \(Q\) projectively. Cut by successive hypersurfaces containing the image of \(T_0\), keeping the free part smooth and cutting down every remaining component of the nonfree part. At each step impose nonvanishing at one closed point of each such component. To see that such cuts exist, use \cite[Theorem 1.1]{Gunther}. Write \(U_0\) for the current smooth free open, \(T_1\) for the prescribed image and \(Y\) for the finite set off that open at which we want nonvanishing. For every subset \(Y'\subset Y\), apply the theorem to sections vanishing on \(T_1\cup Y'\). The intersection with \(U_0\) is always \(T_1\), whose strata of embedding dimension zero or one have stratum dimension plus embedding dimension at most two, strictly below the current dimension, at least four. The conditional smoothness density is therefore the same positive number \(c_1\) for all \(Y'\). By Serre vanishing these additional vanishings have relative density \(q^{-\sum_{y\in Y'}\deg y}\) among all sections containing \(T_1\). Inclusion--exclusion gives positive density \(c_1\prod_{y\in Y}(1-q^{-\deg y})\) for simultaneous smoothness and avoidance. This also handles a zero-dimensional boundary.

Pull the hypersurfaces back to the original projective space. Each is a positive multiple of a hyperplane as a divisor class, by finiteness. The inverse image is smooth of the expected dimension since it is over the free locus, and it contains the prescribed data. It is a complete intersection by the number of equations and the dimension, hence geometrically connected. This proves \eqref{eq:frob}. Neither averaging by \(|\Gamma|\) nor an infinite-field general-position argument is used.
\end{proof}

Let \(U\to D\) be the marked right \(H\)-torsor. The zero-coordinate section over \(H_d\) in \eqref{eq:lower} lifts its restriction to \(D_d\) to a right \(\Gamma\)-torsor. This is a smooth projective curve, possibly disconnected. Use it as the prescribed curve over \(\F_q\), changing the right action to a left action by inversion. Apply Lemma~\ref{lem:bert} and take
\[
       \mathcal Y=(W\times_{\F_q} U)/\Gamma,\qquad
       \gamma(w,z)=(\gamma w,z\,\pi(\gamma)^{-1}),
\]
where \(\pi:\Gamma\to H\). The fibres are forms of \(W/V\), smooth and geometrically integral. The linearization descends the hyperplane, giving a smooth projective model over \(D\). The lifted curve maps equivariantly to both factors, so its graph gives a section over \(D_d\). Let \(Y/L\) be the generic fibre.

Let \(U^{(r)}\) be the component over \(D_r\) through the chosen marking, with group \(H_r\). The generic fibre \(Z_r\) of
\[
                    (W\times_{\F_q}U^{(r)})/\Gamma'_r
\]
is a finite \'etale cover of \(Y_{L_r}\). Indeed the group for the original quotient on that component is the entire inverse image of \(H_r\). At a place of degree \(f\) over \(\F_{q^r}\), lift the corresponding Frobenius translation to an element \(\gamma\in\Gamma'_r\). A point satisfying \(\mathrm{Fr}_q^{rf}w=\gamma^{-1} w\) gives a rational point in the residue fibre of the auxiliary quotient. Hensel lifting applies to its smooth model. Thus
\begin{equation}\label{eq:local}
                Y(L_d)\ne\varnothing,\qquad
                Z_r(\A_{L_r})\ne\varnothing\quad(r\ge1).
\end{equation}
There is no simultaneous choice of local Frobenius lifts to be made globally.

\subsection{Induction to the prescribed field}
Set
\[
          X=\res_{L/k}Y,\qquad X'_r=\res_{L_r/k_r} Z_r.
\]
Here \(\res\) means Weil restriction. The products after \'etale splitting, with the descended exterior tensor products of the ample line bundles, give smooth projective varieties and finite \'etale maps \(X'_r\to X_r\). The same construction works relatively away from the branch locus. Adjunction gives \(X(k_d)\ne\varnothing\) and \(X'_r(\A_{k_r})\ne\varnothing\), since locally the tensor product of fields is the product of the corresponding completions, even at a ramified place.

Put \(T=\Hom_k(L,K)\), with distinguished embedding \(1\). Full constants imply that \(L\) and \(k_r\) are linearly disjoint. Thus \(T=J_r/J_{L,r}\) is transitive at every level. The representatives can be chosen in \(J_r\) afresh at that level. The geometric universal finite cover is \(W^T\), the product indexed by \(T\). Indeed the geometric fundamental group of \(W\) is trivial by Lefschetz, and one uses the product theorem for proper schemes. The deck module and its Cartier dual are
\[
           \mathcal V=\Ind_{J_{L,r}}^{J_r} V,\qquad
           \mathcal M=\Ind_{J_{L,r}}^{J_r} M.
\]
These are restrictions of level-one modules. In particular the geometric fundamental group is finite abelian, and the Albanese is zero by the first rational \(\ell\)-adic cohomology, \(\ell\ne p\).

At a ramified place inertia acts nontrivially on \(T\), also for non-Galois \(L\). Since \(B\ne0\) and \(p\nmid |B|\), choose \(\ell\mid e\), so \(\ell\ne p\). By Lemma~\ref{lem:slots} there are at least two slots. For some \(i\) we have \(\ell\mid n_i\), so \(\Hom(V_i,\Z/\ell)\ne0\) on the underlying groups. The summands indexed by \(T\) in
\[
 H^1(X_{\bar k},\Z/\ell)=\Hom(\mathcal V,\Z/\ell)
\]
are then permuted nontrivially. This contradicts smooth proper base change if a good model exists. Upon splitting all the embeddings locally the product of the good models is available. If \(L/k\) is tame, the splitting can be made tamely. These arguments establish the geometric and reduction assertions of Theorem~\ref{thm:main}.

\section{The arithmetic extension and its Brauer classes}\label{sec:extension}

For each \(r\) choose representatives \(s_t\in J_r\) of \(t\in T\) with \(s_1=1\), and put \(\rho(\sigma,t)=s_{\sigma t}^{-1}\sigma s_t\in J_{L,r}\). Use \(u\) also for the pullback from \(H\). Write \(E^L_r=V\times_u J_{L,r}\). The group of semilinear lifts on \(W^T_K\) is
\begin{equation}\label{eq:wreath}
 E_r=\mathcal V\times_{u^*} J_r,\qquad
 u^*(\sigma,\tau)_{\sigma\tau t}=
                u(\rho(\sigma,\tau t),\rho(\tau,t)).
\end{equation}
To check the sign, a marked right torsor with \(\sigma z=z h_\sigma\) satisfies
\(
 [\sigma w,\sigma z]=[\widetilde h_\sigma\,\sigma w,z]
\)
for any lift \(\widetilde h_\sigma\). Thus in the single factor the scalar action is followed by the chosen lift of the marked translation. A lift taking factor \(t\) to factor \(\sigma t\) uses the lift of \(\rho(\sigma,t)\) between the transported markings. Composition and the identity \(\rho(\sigma\tau,t)=\rho(\sigma,\tau t)\rho(\tau,t)\) give \eqref{eq:wreath}. The subgroup for \(X'_r\) is
\[
        E'_r=\mathcal V(r)\times_{u^*}J_r,\qquad
        \mathcal V(r)=\Ind_{J_{L,r}}^{J_r} V(r).
\]
Representatives can be chosen anew in \(J_r\) at each level.

\begin{lem}\label{lem:cl}
There is a natural identification
\begin{equation}\label{eq:cl}
                         \Br X_r=H^2(E_r,K^\times)
\end{equation}
compatible with restriction to the lower cover, to completions with their own separable closures, and to the single-factor calculation over \(L_r\) via the evaluation map. In the last comparison the group map is projection from the stabilizer of the distinguished factor.
\end{lem}
\begin{proof}
Over a separably closed field \(K\) as above, \(\Pic W_K=\Z\) by Grothendieck--Lefschetz and \(\Br W_K=0\). For the Brauer assertion, flat Lefschetz for global complete intersections \cite[Theorems 1.1.1(i) and 3.3.5(i)]{CZ} gives an isomorphism in degree two for \(\mu_n\), for every positive \(n\), even when \(p\mid n\). Indeed the ambient projective space and the global complete intersection are syntomic over the field. Since the latter has dimension three, the cone lies in degrees at least three. Use flat Kummer and the projective-space calculation. Over any field extension \(F/K\) the same argument over a separable closure, followed by descent, gives \(\Pic W_F=\Z\) and \(\Br W_F=\Br F\). The hyperplane descends and \(H^1(F,\Z)=0\).

On a product \(P\times W_K\) of these factors, restrict a line bundle to the generic fibre over \(P\) and subtract its hyperplane degree. What remains is represented by a vertical divisor, the pullback of a divisor on \(P\). Indeed the inverse image of a prime divisor is integral with multiplicity one, and no divisor lies over a subset of codimension at least two. The summands are independent by restriction to the factors. Any Brauer class on the product comes on the generic fibre from \(K(P)\). Evaluation on a section defined by a \(K\)-point of \(W\) extends that class over \(P\), and injectivity into the function field on a regular integral scheme \cite[Theorem 1.2]{Ces} gives equality everywhere. Such a point exists by smoothness over a separably closed field. Induction proves
\[
                 \Pic(W_K^T)=\Z[T],\qquad \Br(W_K^T)=0.
\]

Take finite Galois splitting fields over \(k_r\) large enough to carry all finite markings and their conjugates. The product of the covers over such a field is Galois over \(X_r\), with group the corresponding finite extension in \eqref{eq:wreath}. In the directed limit Cartan--Leray has units \(K^\times\) with their discrete topology and geometric terms as just computed, by continuity. The invariant generator of the permutation Picard module descends by the linearized exterior tensor product. Hence the Picard transgression vanishes. Also \(H^1(E_r,\Z[T])=0\) by Shapiro and the absence of nonzero continuous homomorphisms from a profinite group to \(\Z\). This gives \eqref{eq:cl}. For localizations the permutation set may have several orbits. The exterior tensor product for \emph{each} orbit descends by the same linearization and the first cohomology still vanishes. This also works over the lower cover. Projection of the product of covers to the chosen factor lifts evaluation. Naturality of the finite-level maps gives the claimed compatibilities.
\end{proof}

\subsection{The complete local kernel}\label{sec:ker}
The image of a class in \(H^2(\mathcal V,K^\times)\) can be viewed as its alternating commutator pairing. Indeed \(\mathcal V\) has order prime to \(p\) and \(K^\times\) is divisible by that order, so abelian extensions of \(\mathcal V\) split. These pairings inject under extension to a local separable closure. Thus a class constant at even one completion vanishes geometrically. The same argument identifies the geometric kernel over a separable and an algebraic closure here. We call this kernel and its image modulo constants algebraic.

The degree-two edge sequence for \(\mathcal V\subset E_r\), modulo the image of the field, injects the geometric kernel into \(H^1(J_r,\mathcal M)\). Local compatibility, Shapiro and \eqref{eq:sh} give
\begin{equation}\label{eq:edge}
 \Kloc(X_r)\lhook\joinrel\longrightarrow\Sh^1(k_r,\mathcal M)
                   \ \simeq\ \Sh^1(L_r,M)\ \simeq\ B .
\end{equation}
Locally one decomposes the induced module by the places above each place. We give explicit classes realizing these generators. The calculation will also fix the normalization of the invariant sum.

First work over \(L\) and write group cochains additively, including roots of unity. On \(E^L_1=V\times_u J_{L,1}\) let \(p_i(v,\sigma)=v_i\), so \(dp_i=-a_i u_i\). Choose a slot \(t\in S\), and the additive section \(s_i:V_i\to P_i\) with value zero in this slot. Then
\begin{equation}
                 \Delta h_i=a_i b_i+d(s_i p_i)\label{eq:lift}
\end{equation}
defines a cocycle \(h_i\in Z^2(E^L_1,\mu_{n_i})\), since projection to \(V_i\) is zero. The cochain \(b_i\) is inflated. Use its Brauer class via \eqref{eq:cl} in the single-factor case. By the local splitting, \eqref{eq:lift} makes it the constant class \(a_i b_{iw}\) at every place. The sum is \(a_i/n_i\) on degree-one cycles.

The group edge of \eqref{eq:lift} is, up to a common sign convention, the boundary of the slot in the \(i\)-th dual sequence, with no other component. For clarity the restriction to \(V^2\) and the values \(h_i(v,g)\), \(v\in V,\ g\in E^L_1\), vanish. The conjugation error of this splitting of \(V\), evaluated on \(v\) for \(g\) over \(\sigma\), is
\[
                  \sigma s_i(\sigma^{-1}v_i)-s_i(v_i).
\]
It is the character represented by \(t-\sigma t\) in \(M_i\), since the two additive representatives have been made zero in slots \(\sigma t,t\) respectively. This is the standard extension description of the edge, obtained by comparing conjugation of the lift of \(\sigma^{-1}v\) with the lift of \(v\). The same computation after restriction gives the full generator in \eqref{eq:sh} for every \(r\), even when \(a_i=0\).

\subsection{Transfer and local degree}
We spell out the transfer because an extra factor of \(a\) here would change the theorem. An element \(g\in E_1\) over \(\sigma\) has a component \(g_t\in E^L_1\) over \(\rho(\sigma,t)\), taking the factor at \(t\) to the one at \(\sigma t\). In particular \((g g')_t=g_{\tau t}g'_t\) for \(g'\) over \(\tau\). With additive notation for roots of unity form the cocycle
\begin{equation}
          H_i(g,g')=\sum_{t\in T}s_{\sigma\tau t}
                                  h_i(g_{\tau t},g'_t).\label{eq:transfer}
\end{equation}
For the cocycle identity take a third element \(g''\) over \(\upsilon\) and start in slot \(t\). Put \(x=g_{\tau\upsilon t}\), \(y=g'_{\upsilon t}\), \(z=g''_t\). Reindexing the last term and using \(\sigma s_t=s_{\sigma t}\rho(\sigma,t)\), the coboundary in that slot is the transport by \(s_{\sigma\tau\upsilon t}\) of
\[
 xh_i(y,z)-h_i(xy,z)+h_i(x,yz)-h_i(x,y)=0 .
\]
Here \(x\) acts on coefficients through its image in the stabilizer. The same reindexing in degree one carries coboundaries to coboundaries. This is also the usual finite-index corestriction from the stabilizer of the distinguished factor, after pullback by projection. In particular changing the transporters changes no class. To see the interpretation directly, use the evaluation map \(X_L\to Y\) and the lift \(W^T\to W\) at the distinguished factor. The stabilizer is the inverse image of \(J_{L,1}\) in \(E_1\). Products over sheets in the transfer on units give exactly the sum \eqref{eq:transfer}. At any \(r\), restriction agrees with the same construction over \(k_r\), by the single double coset \(J_r\backslash J_1/J_{L,1}\), or finite \'etale base change for this evaluation and transfer.

Locally, partition the embeddings by decomposition-group orbits. In each orbit the corresponding \(h_i\) is a constant class over the associated completion \(L_w\), so \eqref{eq:transfer} is a constant over \(k_v\), the sum of the corestrictions of those constants. This is the same finite-index formula now with one summand per place \(w\mid v\). The invariant of a corestriction from \(L_w\) equals the invariant there, hence the global sum is exactly \(\theta(1_i)\), with no factor \(a\). Restriction to the constants of degree \(r\) and evaluation in local degree \(h\) give \(rh\theta(1_i)\).

For the edge in \eqref{eq:edge}, restrict the conjugation calculation to \(J_{L,r}\) and evaluate the resulting character on the distinguished \(V\). This is precisely the Shapiro map. Only the distinguished term in \eqref{eq:transfer} contributes to the conjugation error because the other components of that \(V\)-element are zero, the distinguished embedding is fixed, and the cocycles are normalized. This gives the same generator as in the one-factor calculation above even if \(\theta(1_i)=0\). Thus \eqref{eq:edge} is an isomorphism with these generators, which have representatives of actual order \(n_i\) since \eqref{eq:transfer} is valued in \(\mu_{n_i}\) and the edge has order \(n_i\). Identifying \(1_i\) with the image of \(H_i\) fixes the sign by this convention. Restriction is the identity and corestriction is multiplication by the degree in the constant tower by the restriction--corestriction identity. At an inseparable local closed point we take the invariant of the restricted field class in its residue field. This multiplies the invariant by the full degree as in Section~\ref{sec:statement}, without inseparable corestriction.

For a global closed point of residue field \(E/k_r\), apply reciprocity over \(E\) to each evaluated class. At any place \(v\) of \(k_r\) a local field class contributes its invariant multiplied by \(\sum_{w\mid v}[E_w:(k_r)_v]=[E:k_r]\), by the degree formula on normalized curves. This also covers inseparable points. It follows that \(r[E:k_r]\theta=0\), so the degree is divisible by \(d/\gcd(d,r)\). The point over \(k_d\) gives a point over \(k_{\mathrm{lcm}(d,r)}\), an extension of exactly this relative degree. Its image must have the same degree, proving the index and minimum assertions.

\section{Exponent and simultaneous tests}\label{sec:power}

A class on the product cover need not be the transfer of a class on one factor. In particular commutators can pair different blocks and different embeddings. We handle them all at once.

\begin{lem}\label{lem:sign}
Suppose a group acts by permutations on a finite set partitioned into blocks, permuting the blocks. Suppose all orbits inside each block under its stabilizer have size divisible by four. On the binary permutation module modulo the all-ones vector of each block, every invariant alternating form admits an invariant quadratic refinement.
\end{lem}
\begin{proof}
Pull the form back, with matrix \(b_{uv}\). For a vector with coordinates \(x_u\) take
\[
                            \sum_{u<v} b_{uv}x_u x_v .
\]
The sum over unordered pairs is invariant, with polar form the given pullback. It vanishes on each block relation. Indeed the orbit of an ordered pair in the block under its stabilizer has size divisible by the orbit size of its first entry, and forgetting order divides by at most two. Every orbit of unordered pairs within the block is therefore even. The relations lie in the radical of the polar form, so the quadratic function kills their span and descends.
\end{proof}

When \(e\) is even this applies to \(\mathcal V/2\mathcal V\) and to any sum of the induced even primary blocks modulo two. There is one relation for each copy of \(S\) indexed by \(i,t\). Its stabilizer acts on that copy with orbit sizes divisible by \(N\) by Lemma~\ref{lem:slots}. The twist on binary coefficients is trivial.

\begin{prop}\label{prop:exponent}
Every class in \(D(X_r)\) is killed by \(e\).
\end{prop}
\begin{proof}
Represent the class upstairs by an extension of \(E_r\) by \(K^\times\) with its given scalar action. Over \(\mathcal V\) the extension is central. Normalize individual lifts of \(v\in\mathcal V\) to have \(e\)-th power one, possible because \(e\) is prime to \(p\). In the pushout by the \(e\)-power map the images of these lifts are independent of the choices and are equivariant under conjugation. Their multiplication discrepancy is the \(e\)-th power of the original discrepancy. By the class-two power identity this is, up to inversion, the commutator raised to \(\binom e2\). The commutator is an alternating pairing into \(\mu_e\).

For odd \(e\) this discrepancy is one. For even \(e\) it factors through an invariant sign pairing on \(\mathcal V/2\mathcal V\). Lemma~\ref{lem:sign}, in multiplicative sign notation, corrects the lifts into a normal splitting. Quotient by the image of the splitting gives an extension of \(J_r\) by \(K^\times\). Thus the pushed-out class comes from the field, as required. All splittings over finite kernels are continuous. The coordinate sections over the Galois groups used for cochains come from the finite markings.
\end{proof}

The generators in \eqref{eq:edge} show the exponent is exactly \(e\). The next step uses actual \(m\)-torsion extensions and a different power map.

\begin{prop}\label{prop:test}
If \(r\,\theta(B[j])=0\), the pullback of every class in \(T_j(X_r)\) to the same \(X'_r\) is a field class.
\end{prop}

\begin{proof}
The hypothesis is equivalent to
\begin{equation}\label{eq:div}
                 \gcd(n_i,j)\mid r a_i\qquad\text{for every }i.
\end{equation}
By Proposition~\ref{prop:exponent} work one prime \(\ell\mid\gcd(e,j)\) at a time, letting \(m\) be the \(\ell\)-part of \(\gcd(e,j)\). A Brauer class of quotient order dividing \(m\) can be adjusted by a constant to have actual order dividing \(m\). Indeed \(\Br k_r\) is divisible. Divide its finite tuple of invariants and correct their torsion sum at one place. Thus the tests by actual \(j\)-torsion and by \(T_j\) agree on common-degree families, since the adjustment is a field class. By \eqref{eq:cl} and the power sequence on \(K^\times\), we can now use an extension of \(E_r\) by \(\mu_m\).

\smallskip\noindent\textit{Removing unused blocks.}
First quotient out all summands of \(\mathcal V\) of order prime to \(\ell\). Inflation for \(\mu_m\) is an isomorphism by averaging, compatibly with restriction to \(E'_r\) and its image. For the remaining \(i\) with \(n_i\le m\), condition \eqref{eq:div} forces \(g_{ir}=n_i\) and the corresponding entries of \eqref{eq:wreath} vanish. Setting these coordinates to zero therefore gives a subgroup containing the image to be tested. Restrict to this subgroup \(E_+\), writing
\[
      \mathcal V_+=\bigoplus_{\substack{n_i>m\\ n_i\ \ell\text{-power}}}
                      \Ind_{J_{L,r}}^{J_r}V_i .
\]
We have \(1\to\mathcal V_+\to E_+\to J_r\to1\). Its factor set has values in \(m\mathcal V_+\), and the image to be tested in \(E_+/m\mathcal V_+\) lies in the zero-coordinate section. An empty sum causes no problem. Projection to the retained coordinates identifies \(E_+\) also as a quotient of \(E_r\). It splits over every completion, since \(X_r\) has local points.

\smallskip\noindent\textit{Normalizing powers of the lifts.}
Over \(\mathcal V_+\) let \(B_0\) be the commutator of the \(\mu_m\)-extension. On the entire \(i\)-th induced summand, the \(n_i\)-th power of a lift gives a character \(\delta_i\) with values in \(\mu_m\). It is independent of the lift and conjugation-equivariant. It is multiplicative because \(m\mid\binom{n_i}{2}\), including at two since \(n_i>m\).

There is an equivariant character \(\lambda_i\) into \(\mu_{n_i}\) with
\[
                           \lambda_i^{n_i/m}=\delta_i .
\]
In the augmentation description of \eqref{eq:sequences} the coefficient twist cancels. In the distinguished copy lift the coefficient vector modulo \(m\) to one modulo \(n_i\), keeping it constant on each stabilizer orbit. The sum of the lifted entries vanishes modulo \(n_i\) since the orbit sizes are multiples of \(n_i\). Transport this choice to every copy by conjugation. Stabilizer invariance gives well-defined vectors satisfying the separate augmentation relation in every copy.

Combine the \(\lambda_i\) into \(\lambda:\mathcal V_+\to K^\times\). Its transgression in \(\Br k_r\) vanishes locally by local splitting of \(E_+\), hence globally by injectivity of the global Brauer localization map. Extend \(\lambda\) to a one-cocycle on \(E_+\). Subtract its boundary for the \(m\)-power sequence, which has zero image in \(H^2(E_+,K^\times)\). Over the \(i\)-th summand the extension representing the boundary has pairs \((v,z)\) with \(z^m=\lambda_i(v)\). Thus \((v,z)^{n_i}=(0,\delta_i(v))\). Subtraction makes the \(n_i\)-th power of every lift on this summand one. The boundary restricts to a symmetric cocycle on the abelian kernel, since it comes from pulling back the power map on \(K^\times\). Thus it leaves the commutator unchanged.

\smallskip\noindent\textit{The lower subgroup.}
Take \(Q=1\) for odd \(m\). For even \(m\), let \(Q\) refine \(B_0^{m/2}\) on \(\mathcal V_+/2\mathcal V_+\) by Lemma~\ref{lem:sign}. The function from \(\mathcal V_+\) into the corrected extension given by
\[
                       v\longmapsto\widetilde v^{\,m}Q(v)
\]
lies over \(mv\). It is independent of the lift and equivariant, and is multiplicative by the class-two identity. It kills the kernel of multiplication by \(m\). Indeed that kernel is generated on each summand by multiples of \(n_i/m\). The normalized powers kill these and \(n_i/m\) is even when a sign correction is needed. In particular, if \(mv=mw\), then the images of \(v\) and \(w\) under the corrected map agree. This gives a section on \(m\mathcal V_+\). Its equivariance under conjugation makes its image normal. Dividing by it exhibits the corrected extension as inflated from \(E_+/m\mathcal V_+\). Restriction to the zero-coordinate section there comes from \(J_r\). Returning to \(K^\times\) removes the boundary adjustment and proves the proposition. For \(m=2\) and \(n_i=4\), a normalized lift has fourth power one. The sign refinement cancels the commutator in the square of a product and is trivial on doubles. Thus the corrected square map kills \(2V_i\), as needed.
\end{proof}

If \(rh\,\theta(B[j])=0\), use Proposition~\ref{prop:test} at level \(rh\). Map local points of \(X'_{rh}\) to \(X_{rh}\) and push down at each place from all places above it. This gives effective local zero-cycles of degree \(h\). Restriction carries \(T_j(X_r)\) into \(T_j(X_{rh})\). The local projection formula and reciprocity for the field classes on the cover give simultaneous orthogonality. Conversely, if \(rh\,\theta\) is nonzero on \(B[j]\), choose a witness there. The sum of the representatives \eqref{eq:transfer} with the specified coefficients has actual order dividing \(j\), since the individual multiples do. Its invariant sum obstructs even signed local zero-cycles of degree \(h\). This proves (4) of Theorem~\ref{thm:main}.

\subsection{A common infinite subgroup}
In a maximal-exponent block for each prime, take the character given by the all-ones coefficient vector on each copy. The augmentation is zero by Lemma~\ref{lem:slots}. Combining these into a character \(\lambda:\mathcal V\to\mu_e\) gives an invariant of order \(e\). Its transgression in \(H^2(k,\mu_e)\) is locally zero since \(E_1\) splits locally. Kummer and global reciprocity make it zero. Lift \(\lambda\) to \(\widetilde\lambda\in H^1(E_1,\mu_e)\). For a character \(\psi\in H^1(k,\Z/e)\), take the cup of its inflation with \(\widetilde\lambda\). The Brauer image has order dividing \(e\), is algebraic and has edge \(\pm\psi\lambda\) by the conjugation formula of Section~\ref{sec:ker}.

Choose distinct places \(v_b\) split completely in one finite Galois extension trivializing \(\mathcal M\) and containing \(\mu_e\). There are infinitely many by Chebotarev. Over that field take a Kummer element with valuation one at one place above \(v_b\), valuation zero at the others above it and at every place over the earlier \(v_c\). This is weak approximation. Identify \(\mu_e\) there with \(\Z/e\) and corestrict the Kummer character to \(\psi_b\) over \(k\). At \(v_b\) exactly one summand of the local corestriction has full inertia order \(e\) and the others are unramified. At each earlier selected place \(\psi_b\) is unramified.

Any nonzero finite combination modulo \(e\) is detected on inertia at its earliest contributing place. The module is unramified there, so all coboundaries vanish on inertia. Extension of constants does not change inertia. Thus the classes yield a common copy of \(\bigoplus_{b\ge1}\Z/e\) in the algebraic part at every level, intersecting the local kernel trivially. This finishes Theorem~\ref{thm:main}.

\section{Prescribing the bad places}\label{sec:choices}

We now apply Theorem~\ref{thm:main}. The first assertion of Theorem~\ref{thm:places} follows on taking \(L=k\). For the others we construct the map of curves explicitly.
 
For any nonempty finite set \(S_0\) of closed points of the base, there exists such an \(X\) of dimension \(3p\) bad at precisely \(S_0\). Use Theorem~\ref{thm:main} with the Artin--Schreier extension defined by \(z^p-z=f\), prescribing poles of sufficiently large orders \(m_s\) prime to \(p\) exactly at \(s\in S_0\), by Riemann--Roch with nonzero prescribed leading terms. This cover is geometrically connected by the pole test, and totally ramified at those places and unramified elsewhere. The different exponents \((m_s+1)(p-1)\) give positive genus by taking the orders large. In particular a single prescribed rational point suffices over a rational function field. For odd \(p\), a double cover of a rational base branched at one degree-four point also gives dimension six, using the square root of an irreducible quartic. Thus one bad closed point and dimension six suffice over every rational function field, if its degree is free to vary. The everywhere good construction in dimension three remains available over every positive-genus base.

For the rational base one can also prescribe tame ramification exactly at any \(S_0\) of total geometric size \(b=\sum_{s\in S_0}\deg s\ge3\). Take \(n\ge2\) prime to \(p\) with \(n^{b-1}(b-2-b/n)\ge0\). Over the algebraic closure choose one linear form per geometric point vanishing there, compatibly permuted by Frobenius (choose coefficients in the point's residue field). They exhibit a line in \(\mathbf P^{b-1}\). In the correspondingly permuted coordinates take the inverse image of the line under coordinatewise \(n\)-th powers. Both spaces and the map descend over \(\mathbf F_q\) by the permutation descent datum. The line is the original rational base. Its inverse image is a geometrically connected smooth curve. Indeed, off the branch this is \'etale, and adjoining the \(n\)-th roots of the \(b-1\) ratios to the last form has degree \(n^{b-1}\) by the separate valuation-one tests in Kummer theory. At a branch point only one coordinate vanishes. Use a different nonzero denominator. Locally this is an \'etale base change of taking the \(n\)-th root of a parameter. The cover is finite flat of that degree, and Riemann--Hurwitz gives
\[
                   2g-2=n^{b-1}(b-2-b/n).
\]
It has the required full constants and positive genus. For \(b=3\), \(p\ne3\), a smaller-degree choice is \(z^3=f\) with \(f\) the separable homogeneous binary cubic of the three points, in the line bundle \(\mathcal O(1)\) over the base. The same local test and Riemann--Hurwitz give degree three and genus one without any roots-of-unity assumption on the constants.

\section{Why small tame support is restrictive}\label{sec:necessity}

In this section \(k=\F_q(t)\), and \(X/k\) is any smooth projective geometrically integral variety. The completion of the geometric component group below includes its torsion. We use a separate \(N\) for this group, unrelated to the integer in Section~\ref{sec:curve}.

\subsection{From local constancy to the Picard group}
Write
\[
       P=\operatorname{Pic}(X_{\bar k}),\qquad
       A=\operatorname{Pic}^0(X_{\bar k}),\qquad N=P/A .
\]
These are groups of geometric points, and \(A\) is the point group of the reduced Picard variety over the algebraic closure. Use \(P_v,A_v,N_v\) after passing to an algebraic closure of \(k_v\). Then \(N\to N_v\) is an isomorphism by invariance under algebraically closed extension, see \cite[Proposition 3.1]{MP}. In contrast, we do not identify all of \(A\) with \(A_v\).

For every prime \(\ell\ne p\) there is an injection
\begin{equation}
       \mathcal B(X)\{\ell\}\hookrightarrow
       \ker\left(H^1(k,P)\longrightarrow\prod_v H^1(k_v,P_v)\right)\{\ell\}.\label{eq:picinj}
\end{equation}
Project a Brauer lift to its \(\ell\)-primary part by the Chinese remainder theorem on its order. The geometric Brauer group on \(\ell^a\)-torsion is unchanged by algebraically closed extension. Use Kummer, proper base change, and \(P/\ell^a=N/\ell^a\) by divisibility of \(A\). Geometric triviality at a single completion therefore implies geometric triviality globally. The passage from the separable to the algebraic closure does not lose prime-to-\(p\) classes. \'Etale cohomology with invertible finite coefficients is invariant under this radicial extension, and the Picard comparison is an isomorphism after inverting \(p\). For the latter, descend a line bundle to a finite purely inseparable extension, use its norm and the purely inseparable pullback formula (or raise transition functions to a sufficiently large \(p\)-power). For example a high power of absolute Frobenius on the scalar extension factors through the smaller field as a map of schemes. The kernel is also \(p\)-primary by norm. Use Hochschild--Serre over the separable closure, modulo the image of the field Brauer group. The map on \(H^1\) of Picard groups again has \(p\)-primary kernel and cokernel, by continuity on discrete modules. A bundle defined over a finite extension is fixed by the subgroup fixing its maximal separable subextension, since purely inseparable roots are unique. These arguments apply over completions as well. All maps in \eqref{eq:picinj} are compatible with localization.

At a good place, inertia acts trivially on \(N/\ell^a\) for all \(a\), by the injection into \(H^2(X_{\bar k_v},\mu_{\ell^a})\) and smooth proper base change. It also acts trivially on \(P[\ell^a]\) by degree-one Kummer. In particular it acts trivially on \(N_\ell=N\otimes\mathbf Z_\ell\), equipped below with the discrete topology. The global action on this last module is through a finite group because \(N\) is finitely generated with continuous discrete action.

\subsection{The component group}
Suppose first that the action on \(N_\ell\) is unramified everywhere. Its finite image is cyclic since the geometric projective line has no nontrivial finite \'etale cover. Then
\begin{equation}
              \ker(H^1(k,N)\to\prod_v H^1(k_v,N))\{\ell\}=0.\label{eq:nsvanish}
\end{equation}
Indeed we may test vanishing in \(N_\ell\). On finite quotients this follows by flat base change of the finite group cochain complex and finite generation, and continuous cocycles factor through finite quotients. A locally trivial cocycle with values in \(N_\ell\) restricts on the kernel of the action to a homomorphism. It is zero there by Chebotarev over the splitting field of the action, applied to its finite image. Hence the class inflates from the finite action group. Some decomposition group surjects onto this cyclic image by Chebotarev, giving zero by injectivity of inflation.

Now suppose the action is tame with support of total geometric size at most two. After splitting the possible quadratic point by a quadratic extension of constants, the support consists of at most two rational points. If it is empty use \eqref{eq:nsvanish}. Otherwise one decomposition group at a rational point of that support surjects onto the entire finite action group. Indeed, after extension to algebraically closed constants, a connected tame Galois cover branched at at most two prescribed points is either trivial or totally ramified at both. For degree \(m\), include an unramified point if needed. The tame Riemann--Hurwitz formula reads \(2g-2=-m/e_1-m/e_2\), forcing \(m/e_1=m/e_2=1\). Thus the inertia image is the entire geometric image. The decomposition group also surjects onto the constant quotient by rationality. The proof of \eqref{eq:nsvanish} now applies verbatim. Since \(A=0\) when the geometric Albanese is zero, \eqref{eq:picinj} gives the asserted vanishing for that case after splitting the support. Restriction followed by corestriction gives the final assertion over the original field.

\subsection{The connected part with everywhere good reduction}
Let \(\xi\) be in the right side of \eqref{eq:picinj} assuming good reduction everywhere. By \eqref{eq:nsvanish} its projection to \(H^1(k,N)\) is zero, so \(\xi\) comes from \(H^1(k,A)\). We may choose a lift of \(\ell\)-power order since degree-one cohomology of a profinite group with discrete coefficients is torsion (factor the cocycle through a finite quotient with values in the fixed submodule of the kernel). For the primary lift, project any torsion lift to its \(\ell\)-primary part by the Chinese remainder theorem on its order. By divisibility of \(A\) the lift comes from
\[
                       z\in H^1(k,A[\ell^a])
\]
for sufficiently large \(a\). The key point is that this particular finite-module class is unramified everywhere even though we only know local triviality of its image \emph{in the full Picard group}.

At \(v\), the image of a cocycle for \(z\) in \(P_v\) is \(\sigma\mapsto \sigma L_v-L_v\) for some \(L_v\in P_v\). Specialization on Picard groups to the geometric special fibre is inertia invariant. Over a finite extension defining the bundle, even an inseparable one, the base-changed model over the new valuation ring is smooth and regular. Extend a divisor by closure there and restrict. The special fibre is geometrically integral by smooth proper base change for connectedness and smoothness. The only vertical ambiguity is a multiple of this fibre, the divisor of a uniformizer. Hence restriction to the generic fibre is an isomorphism on Picard groups over this valuation ring. Uniqueness of the extension class gives compatibility with further base change, even ramified, and with Galois action. See also \cite[proof of Proposition 3.3]{MP}. The specialization is injective on \(P_v[\ell^a]\) by the Kummer identification with \(H^1(\mu_{\ell^a})\) over algebraically closed fields and smooth proper base change. In this identification a trivialization of the power of the bundle on the geometric generic fibre can be extended after rescaling by an element of the base field of definition since its divisor is vertical. Hence the specialization used here is the same as the cohomological one.

For every \(\sigma\) in inertia the displayed coboundary specializes to zero. It is itself \(\ell^a\)-torsion, so it vanishes. The embedding \(A[\ell^a]\to P_v[\ell^a]\) is injective. Thus the cocycle for \(z\) vanishes on inertia. Both the action and the cocycle are trivial on the closed normal subgroup generated by inertia. Indeed for \(i\) in inertia the cocycle rule gives \(z(gig^{-1})=gz(i)+(1-gig^{-1})z(g)=0\). Hence both factor through the everywhere unramified quotient \(\operatorname{Gal}(\overline{\mathbf F}_q/\mathbf F_q)\), by the trivial geometric fundamental group of the projective line.

Finally \(F-1\) for arithmetic Frobenius is surjective on \(A[\ell^\infty]\). To see this, \(A[\ell^\infty]\) is a sum of copies of \(\mathbf Q_\ell/\mathbf Z_\ell\), and \(F\) acts by an integral \(\ell\)-adic matrix. At a rational point of the base let \(Y/\F_q\) be the special fibre. Specialization embeds the fixed subgroup into the Frobenius-fixed geometric \(\ell\)-power torsion of its Picard group. These geometric points lie in \(\operatorname{Pic}^{\tau}_{Y/\F_q}(\F_q)\), the rational points of the union of the torsion components. This scheme is of finite type by \cite[Proposition 1.3 and Theorem 4.4]{CJLO} since \(Y\) is proper. Thus the fixed subgroup is finite, without requiring projectivity or a rational point of \(Y\). Consequently \(F-1\) has full rank and is surjective on that divisible group. Choose a preimage of \(z(F)\) under \(F-1\). Its coboundary equals \(z\) in \(A[\ell^\infty]\) by continuity and density of the powers of \(F\). This kills \(\xi\) and proves the everywhere-good assertion. In particular the argument does not require isotriviality of an abelian scheme or a smooth relative Picard scheme.

The same proof applies after extending the constants. This concludes Theorem~\ref{thm:places}. The lower bounds apply even to classes with zero evaluation, and do not exclude other Brauer--Manin obstructions. No dimension optimality, general prescription in characteristic-primary order, or assertion about the index in nonconstant towers is intended.

\subsection*{Related problems and scope}
The finite group in Theorem~\ref{thm:main} may be much smaller than the geometric covering group needed in the construction. For comparison, Biswas and Creutz \cite[Theorem 1.1]{BC} realize finite abelian groups of order prime to the characteristic as subgroups of Tate--Shafarevich groups of elliptic curves over global function fields of odd characteristic. Our use of \eqref{eq:sh} is for finite modules, with simultaneous control of the whole local kernel of a variety with zero Albanese. An earlier paper \cite{RK} treats exact two-power thresholds for genus-one curves of period and index two, including simultaneous placement on a common twist in odd characteristic. The varieties here have zero Albanese, so this construction does not recover that genus-one statement. Here we prescribe the local kernel, its behavior throughout the constant tower and the reduction. For Weil restrictions over number fields see Cao and Liang \cite{CL} for the \'etale Brauer--Manin set, and Chen and Huang \cite{CH} and Zhang \cite{Zhang} for comparisons of Brauer sets. Here the simultaneous order test in the presence of mixed classes uses the explicit arithmetic group in \eqref{eq:wreath}.

\section*{Contributions and AI use}
\begingroup\hyphenpenalty=10000\exhyphenpenalty=10000\emergencystretch=1.5em
\noindent Dr Raj Kadiwar initiated and directed the research programme, established its objectives and commissioned independent critical assessments of the mathematical arguments.\par
\smallskip\noindent OpenAI Codex using GPT-6.3 Astra developed the proofs, wrote and typeset the paper. Separate Codex investigations contributed the embedding, constant field and Bertini arguments, the infinite subgroup calculation and an earlier review.\par
\smallskip\noindent Google Gemini 4 Neon investigated ramification and embedding problems. Gemini and Anthropic Claude Fable 5.2 read an earlier anonymous draft. Gemini prompted clarifications about inseparable points and nonprojective special fibres. In later independent checks of selected passages, Claude examined mixed classes and specialization. Gemini tested the sign correction, transfer and bad reduction. Codex checked conditional algebra in Lean with Mathlib, including the cyclic test, a prime-power bound, corrected powers and transfer on cochains.\par
\smallskip\noindent The author has reviewed the manuscript but has not personally verified every technical proof. Independent specialist verification and full formal verification remain outstanding.
\par\endgroup

\par\addvspace{1.4\baselineskip}
\noindent\begin{minipage}{\linewidth}
\footnotesize\raggedright
\textsc{Dr Raj Kadiwar}\enspace\textperiodcentered\enspace Independent Researcher, London, United Kingdom\par
\href{mailto:\CorrespondenceEmail}{\CorrespondenceEmail}\enspace\textperiodcentered\enspace
\href{\ResearcherORCID}{ORCID 0009-0004-8999-0262}\par
\smallskip
This preprint and its \LaTeX{} source are licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
Third-party material is excluded.\par
\end{minipage}
\end{document}